\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage{mathtools,microtype,xcolor,tikz-cd,enumitem}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{linknavy}{RGB}{30,58,95}
\usepackage[colorlinks=true,linkcolor=linknavy,citecolor=linknavy,urlcolor=linknavy]{hyperref}
\hypersetup{pdftitle={The maximal rank of an n x n x n tensor is n\textasciicircum 2/3+O(n)},
  pdfauthor={Kristoffer Josefsson},
  pdfsubject={Maximal rank of cubic three-way tensors with linear error term},
  pdfkeywords={tensor rank, maximal rank, Segre varieties, regular decompositions of zero, real closed fields}}
\definecolor{copper}{RGB}{176,104,56}
\definecolor{slate}{RGB}{74,88,108}
\definecolor{sage}{RGB}{112,138,106}
\definecolor{crimson}{RGB}{153,27,49}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}{Problem}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)}}
\DeclareMathOperator{\MaxR}{MaxR}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\Rk}{\mathrm R}
\newcommand{\ot}{\otimes}
\newcommand{\cell}{\mathcal C}
\newcommand{\lb}{\ell}
\newcommand{\bp}{\mathbf p}

\title{The maximal rank of an \texorpdfstring{$n\times n\times n$}{n x n x n} tensor\\
is \texorpdfstring{$n^2/3+O(n)$}{n\^{}2/3+O(n)}}
\author{Kristoffer Josefsson}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
The maximal rank of a tensor in $K^n\ot K^n\ot K^n$ is at least
$n^2/3+2n/9+O(1)$, and Buczy\'nski and Micha{\l}ek proved that it is
$n^2/3+O(n^{3/2})$. We show that the error term is linear:
$\MaxR_K(n,n,n)\le3m^2+10m\le n^2/3+14n/3+8$ with $m=\lceil n/3\rceil$,
over $\RR$, over every real closed field and over every algebraically
closed field of characteristic different from two. The proof is a regular
decomposition of zero of length $3m^2+10m$: $3m^2$ terms with bilinearly
parametrized first two factors, whose sum collapses to $10m$ decomposable
tensors, and whose differential splits into $m^2$ cells, each made block
triangular by one specialization with diagonal blocks from five small
integer matrices. This result is formalized in Lean. Over fields of
characteristic zero, the same argument with further finite calculations
lowers the linear coefficient: to $10/3$ for every $n$, with blocks of
dimension two, and to $7/3$ and then $104/45$, with ordinary terms in
crossed two-dimensional subspaces. Finally, no regular decomposition of
zero gives a coefficient below $11/9$, and unions of blocks, the shape of
the earlier constructions, cannot beat the order $n^{3/2}$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $K$ be a field. The \emph{rank} $\Rk_K(T)$ of a tensor
$T\in K^a\ot K^b\ot K^c$ is the least number $r$ of terms in an expression
$T=\sum_{t=1}^r u_t\ot v_t\ot w_t$, and
\[
  \MaxR_K(a,b,c)=\max\{\Rk_K(T):T\in K^a\ot K^b\ot K^c\}
\]
is the \emph{maximal rank} of the format $(a,b,c)$. The decomposable
tensors form a cone of dimension $a+b+c-2$, so a count of parameters gives
\begin{equation}\label{eq:count}
  \MaxR_K(n,n,n)\;\ge\;\Bigl\lceil\frac{n^3}{3n-2}\Bigr\rceil
  \;=\;\frac{n^2}{3}+\frac{2n}{9}+O(1)
\end{equation}
for $K=\RR$ and for every algebraically closed field~\cite[(4.1)]{BM}. By the
theorems of Strassen and Lickteig, the right-hand side is the rank of a
general complex tensor when $n\ne3$~\cite{Strassen1983,Lick}. For the
largest rank, the classical estimates of Atkinson--Stephens and
Atkinson--Lloyd, and their real counterparts due to
Sumi--Miyazaki--Sakata, give
\begin{equation}\label{eq:classical}
  \MaxR_K(n,n,n)\le\frac{n(n+1)}{2}\qquad(K=\RR\text{ or }\CC);
\end{equation}
see~\cite{AS,AL} and~\cite[Theorems~3.4 and~3.7]{SMS}. Buczy\'nski and
Micha{\l}ek~\cite{BM} recently determined the leading term:
$\MaxR_K(n,n,n)=n^2/3+O(n^{3/2})$ for $K=\RR$ and for every algebraically
closed field, with an explicit finite bound $B(n)$ satisfying
$B(n)\ge n^2/3+\tfrac{2\sqrt6}{9}n^{3/2}+\tfrac{2n}{9}$~\cite[Lemma~5.1]{BM}.

We show that the error term is of the same order as in the lower
bound~\eqref{eq:count}.

\begin{theorem}[Linear error term]\label{thm:main}
Let $K$ be $\RR$, a real closed field, or an algebraically closed field of
characteristic different from~$2$. For every $n\ge1$, with
$m=\lceil n/3\rceil$,
\[
  \Bigl\lceil\frac{n^3}{3n-2}\Bigr\rceil
  \;\le\;\MaxR_K(n,n,n)\;\le\;3m^2+10m\;\le\;\frac{n^2}{3}+\frac{14}{3}\,n+8 .
\]
In particular $\MaxR_K(n,n,n)=n^2/3+O(n)$; more precisely
\[
  \frac{2}{9}\,n\;\le\;\MaxR_K(n,n,n)-\frac{n^2}{3}\;\le\;\frac{14}{3}\,n+8,
\]
and $\MaxR_K(n,n,n)\le n^2/3+10n/3$ when $3$ divides $n$.
\end{theorem}

The lower bound is~\eqref{eq:count}, transferred to real closed fields;
the content of Theorem~\ref{thm:main} is the upper bound. Its linear
coefficient is $10/3$ for multiples of three and $14/3$ in general,
because the format is padded to $3\lceil n/3\rceil$. Further finite
calculations sharpen the coefficient in characteristic zero.

\begin{theorem}[Sharper coefficients by calculation]\label{thm:crossed}
Let $K$ be $\RR$, a real closed field, or an algebraically closed field of
characteristic zero. For $n\ge2$ put
\[
  L(n)=\frac{n^2+10n}{3},\quad\frac{n^2+10n+16}{3},\quad\frac{n^2+10n+6}{3}
  \qquad\text{for }n\equiv0,1,2\pmod3 .
\]
\begin{enumerate}
\item $\MaxR_K(n,n,n)\le L(n)\le(n^2+10n+16)/3$ for every $n\ge2$.
\item $\MaxR_K(n,n,n)\le n^2/3+7n/3+3376/3$ for every $n\ge1$, and
  $\MaxR_K(n,n,n)\le48m^2+28m=n^2/3+7n/3$ for $n=12m$.
\item $\MaxR_K(n,n,n)\le n^2/3+104n/45+540\,292/45$ for every $n\ge1$, and
  $\MaxR_K(n,n,n)\le675m^2+104m=n^2/3+104n/45$ for $n=45m$.
\end{enumerate}
\end{theorem}

Each part of Theorem~\ref{thm:crossed} runs the argument of
Theorem~\ref{thm:main} with other local data, and rests in addition on the
nonsingularity of finitely many fixed integer matrices, established by
exact computation (Section~\ref{sec:crossed} and
Appendices~\ref{app:general} and~\ref{app:crossed}). Part~\textup{(i)} avoids the padding with blocks
of dimension two; its seed determinants have odd prime factors, which is
why it is stated in characteristic zero. The bound $L(n)$ is smaller than
the classical estimate~\eqref{eq:classical} for every $n\ge18$, and
smaller than the finite bound $B(n)$ of~\cite[Lemma~5.1]{BM} for every
$n\ge21$; see Table~\ref{tab:compare}. Parts~\textup{(ii)}
and~\textup{(iii)} use a different local model, with the first and second
factors of the ordinary terms in two-dimensional subspaces from two
families of groups, crossed by the labels; the local matrices have order
up to $3\,456$ for $d=12$ and $91\,125$ for $d=45$. Part~\textup{(ii)}
improves on $L(n)$ for every multiple of $12$ and every $n\ge1\,109$.
Part~\textup{(iii)} has the smallest linear coefficient we know,
$104/45\approx2.311$, but a large additive constant; it improves on $L(n)$
for $n\ge11\,746$. Larger members of the model can be found by numerical
search and certified by exact computation, so the coefficient can keep
improving, down to the limit of the model discussed in
Problem~\ref{prob:coefficient}. Theorems~\ref{thm:main}
and~\ref{thm:crossed} concern cubic formats only. The theorem of~\cite{BM}
also covers formats $\lfloor an\rfloor\times\lfloor bn\rfloor
\times\lfloor cn\rfloor$ with fixed $a,b,c>0$ and algebraically closed
fields of characteristic two, which we do not treat.

\begin{table}[t]
\centering
\small\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $\lceil n^3/(3n-2)\rceil$ & $n+\lceil n^3/(3n-2)\rceil$
  & $L(n)$ & $M(n)$ & $B(n)$ & $n(n+1)/2$\\
\midrule
$30$ & $307$ & $337$ & $400$ & $632$ & $420$ & $465$\\
$48$ & $779$ & $827$ & $928$ & $880$ & $1\,008$ & $1\,176$\\
$99$ & $3\,290$ & $3\,389$ & $3\,597$ & $3\,614$ & $3\,870$ & $4\,950$\\
$150$ & $7\,534$ & $7\,684$ & $8\,000$ & $8\,112$ & $8\,640$ & $11\,325$\\
$300$ & $30\,067$ & $30\,367$ & $31\,000$ & $30\,700$ & $33\,120$ & $45\,150$\\
$1\,000$ & $333\,556$ & $334\,556$ & $336\,672$ & $336\,792$ & $351\,900$ & $500\,500$\\
\bottomrule
\end{tabular}
\caption{Bounds on $\MaxR(n,n,n)$. The second column
is the lower bound~\eqref{eq:count}. The third is the least possible length
of a regular decomposition of zero (Theorem~\ref{thm:lower}), a lower bound for every
upper bound obtained by that method. The fourth is
Theorem~\ref{thm:crossed}\textup{(i)}; for $n=1000$
Theorem~\ref{thm:main} gives $338\,008$. The fifth is the length of the
construction behind Theorem~\ref{thm:crossed}\textup{(ii)} in Appendix~\ref{app:crossed}. The sixth is the finite bound
of~\cite[Lemma~5.1]{BM}, and the last the classical
estimate~\eqref{eq:classical}. The entries are derived arithmetic.}
\label{tab:compare}
\end{table}

\paragraph{Regular decompositions of zero.}
The upper bound uses the criterion of~\cite{BM}. Write
\[
  \Phi_r(x)=\sum_{t=1}^r a_t\ot b_t\ot c_t,\qquad
  x=(a_t,b_t,c_t)_{t=1}^r\in(K^n\times K^n\times K^n)^r .
\]
A point $x$ with $\Phi_r(x)=0$ at which the differential of $\Phi_r$ is
surjective is a \emph{regular decomposition of zero} of length $r$. If one
exists over $\RR$ or over an algebraically closed field $K$, then the
image of $\Phi_r$ contains a neighbourhood of zero, every tensor has a
nonzero multiple in it, and $\MaxR_K(n,n,n)\le r$~\cite[Corollary~2.2]{BM}.
A regular decomposition of zero has at least
$n+\lceil n^3/(3n-2)\rceil=n^2/3+\tfrac{11}{9}n+O(1)$ terms
(Theorem~\ref{thm:lower}), so the method cannot give a linear coefficient
below $11/9$.

The regular decompositions of zero of~\cite{BM} are Kronecker products of
a tangent-spanning family in a small format with a cancellation in a split
algebra, and this amplification produces the error term $O(n^{3/2})$. A
family built from disjoint blocks of this kind cannot do better: unions
of blocks need $n^2/3+\tfrac{2\sqrt6}{9}n^{3/2}+O(n)$
terms (Theorem~\ref{thm:block}). The other natural route is to start from
a family of $n^2/3+O(n)$ decomposable tensors whose sum has rank $O(n)$,
and to append a decomposition of the negative of the sum. We follow this
route, with one change: the appended terms are not only used
to cancel the sum, they also take part in the regularity argument.

\begin{theorem}[A regular decomposition of zero of length $3m^2+10m$]\label{thm:family}
Let $K$ be an infinite field of characteristic different from~$2$, and let
$m\ge1$. There is a family of $3m^2$ decomposable tensors in
$K^{3m}\ot K^{3m}\ot K^{3m}$ whose sum is a sum of $10m$ decomposable
tensors, such that the family together with the negatives of these $10m$
tensors is a regular decomposition of zero of length $3m^2+10m$. If $K$
has characteristic zero, it can be taken with integer coordinates.
\end{theorem}

Theorem~\ref{thm:main} follows from
Theorem~\ref{thm:family} and the criterion of~\cite{BM} by restricting
from format $(3m,3m,3m)$ to $(n,n,n)$.

\paragraph{The construction.}
Split each factor into $m$ blocks of dimension three,
$K^{3m}=\bigoplus_{i=0}^{m-1}K^3$. The family consists of $3m^2$
\emph{ordinary} terms, indexed by a pair of blocks $(i,j)$ and a label
$s\in\{0,1,2\}$. The ordinary term $(i,j,s)$ has its first factor in block
$i$, depending linearly on a scalar $\lambda_j$, and its second factor in
block $j$, depending linearly on a scalar $\mu_i$. Its third factor is the
sum of a vector depending on $(s,j)$ and a vector depending on $(s,i)$, and
the labels $0$ and $1$ share the first vector, the labels $1$ and $2$ the
second. Summing over $i$ with $j$ fixed, or over $j$ with $i$ fixed,
collapses the $3m^2$ terms into five decomposable tensors for each block
$j$ and five for each block $i$ (Proposition~\ref{prop:residual}).

For surjectivity, the target $K^{3m}\ot K^{3m}\ot K^{3m}$ splits into the
$m^2$ \emph{cells} $A_{i_0}\ot B_{j_0}\ot C$, where $A_{i_0}$ and $B_{j_0}$
are blocks of the first two factors. Many variations of the terms map into
a single cell, among them some variations of the cancelling terms, and it
suffices that those of each cell span it (Lemma~\ref{lem:cells}). For a
fixed cell we specialize the parameters so that a $27m\times27m$ minor is
block upper triangular, with one special block of size $27$, $54$ or $81$
and copies of a fixed $54\times54$ integer matrix with determinant $-256$
(Proposition~\ref{prop:cell}, Figure~\ref{fig:triangular}). Each of the
$m^2$ minors is a polynomial in the parameters, nonzero by its own
specialization, and a point avoiding the zero set of their product makes
all cells surjective at once.

The argument is uniform in $m$: no step is checked by computation for
individual values of $m$. The only finite computations are the
determinants of five fixed integer matrices of sizes $27$, $54$, $54$,
$81$ and $54$ (Lemma~\ref{lem:seeds}).

\paragraph{Formal verification.}
Theorem~\ref{thm:main}, part~\textup{(i)} of Theorem~\ref{thm:crossed},
Theorem~\ref{thm:lower} and the inequality of Theorem~\ref{thm:block} are
verified in Lean~4 with Mathlib~\cite{Lean4,Mathlib}, using only the
standard axioms (propositional extensionality, classical choice and
quotient soundness), with no unproved placeholders and no trusted external
evaluation.\footnote{Companion Lean~4 formalization at GitHub
(\href{https://github.com/kejace/tensor-rank/tree/main/maxrank-linear-error}{kejace/tensor-rank},
folder maxrank-linear-error), built on the shared core
library
(\href{https://github.com/kejace/tensor-rank-core}{kejace/tensor-rank-core}). Theorem~\ref{thm:lower} is proved in the core library,
the other statements in the first repository.}
The lower bound of Theorem~\ref{thm:main} is formalized over real closed
fields and over algebraically closed fields of characteristic zero, and parts~\textup{(ii)} and~\textup{(iii)} of
Theorem~\ref{thm:crossed} rest on computations that are not formalized.

\paragraph{Organization.}
Section~\ref{sec:prelim} recalls the criterion of~\cite{BM}, the transfer
to real closed fields, and the monotonicity in the format.
Section~\ref{sec:family} defines the family and the cancelling terms.
Section~\ref{sec:cells} splits the differential into cells.
Section~\ref{sec:special} gives the specialization for one cell and the
five integer matrices. Section~\ref{sec:proof} proves
Theorems~\ref{thm:family} and~\ref{thm:main}.
Section~\ref{sec:crossed} explains the ideas behind
Theorem~\ref{thm:crossed}, whose proof is in Appendices~\ref{app:general}
and~\ref{app:crossed},
Section~\ref{sec:limits} proves the two limits of the method quoted
above, and Section~\ref{sec:open} collects open problems.

\section{Preliminaries}\label{sec:prelim}

Throughout, $V_1,V_2,V_3$ are finite-dimensional vector spaces over a field
$K$ and
\[
  \Phi_r\colon(V_1\times V_2\times V_3)^r\to V_1\ot V_2\ot V_3,\qquad
  \Phi_r\bigl((a_t,b_t,c_t)_t\bigr)=\sum_{t=1}^r a_t\ot b_t\ot c_t .
\]
Its differential at $x=(a_t,b_t,c_t)_t$ is the linear map
\begin{equation}\label{eq:differential}
  d\Phi_r|_x\bigl((\dot a_t,\dot b_t,\dot c_t)_t\bigr)
  =\sum_{t=1}^r\bigl(\dot a_t\ot b_t\ot c_t+a_t\ot\dot b_t\ot c_t
  +a_t\ot b_t\ot\dot c_t\bigr),
\end{equation}
whose image is $\sum_t\bigl(V_1\ot b_t\ot c_t+a_t\ot V_2\ot c_t+
a_t\ot b_t\ot V_3\bigr)$. The entries of a matrix of $d\Phi_r|_x$ in
coordinate bases are coordinates of the $a_t,b_t,c_t$, with integer
coefficients.

\begin{definition}[Regular points and regular decompositions of zero~\cite{BM}]\label{def:rdz}
A point $x\in(V_1\times V_2\times V_3)^r$ is \emph{regular} if
$d\Phi_r|_x$ is surjective. A regular point with $\Phi_r(x)=0$ is a
\emph{regular decomposition of zero} of length $r$.
\end{definition}

\begin{theorem}[Regular-cancellation criterion {\cite[Lemma~2.1 and Corollary~2.2]{BM}}]\label{thm:bm}
Let $K=\RR$ or let $K$ be algebraically closed. If
$V_1\ot V_2\ot V_3$ has a regular decomposition of zero of length $r$ over
$K$, then every tensor in $V_1\ot V_2\ot V_3$ has rank at most $r$, that is,
$\MaxR_K(\dim V_1,\dim V_2,\dim V_3)\le r$.
\end{theorem}

Over $\RR$ the proof is the submersion theorem: $\Phi_r$ maps a
neighbourhood of the given point onto a neighbourhood $O$ of $0$; for
$T\ne0$ choose $\lambda>0$ with $\lambda T\in O$, write
$\lambda T=\sum_t a_t\ot b_t\ot c_t$ and replace $a_t$ by
$\lambda^{-1}a_t$. Over an algebraically closed field the same argument
uses openness of smooth morphisms~\cite{BM}.

\begin{remark}[Where the hypotheses on $K$ enter]\label{rem:fields}
Each hypothesis on $K$ in Theorem~\ref{thm:main} is used at exactly one
place. That $K$ is infinite is used only to choose the generic point in
the proof of Theorem~\ref{thm:family}. That the characteristic is not two
is used only because the seed determinants are $\pm2^e$
(Lemma~\ref{lem:seeds}). That $K$ is $\RR$, real closed or algebraically
closed is used only in Theorem~\ref{thm:bm} and
Proposition~\ref{prop:transfer}: a regular decomposition of zero exists
over every infinite field of characteristic different from two, but we
use the criterion that turns it into a rank bound only over these fields.

Over an algebraically closed field $K$ of any characteristic,
Theorem~\ref{thm:bm} is proved as follows. View $\Phi_r$ as a morphism of
affine spaces $\mathbb A^N_K\to\mathbb A^M_K$ with $M=\dim(V_1\ot V_2\ot
V_3)$. Surjectivity of $d\Phi_r$ at $x$ means that some $M\times M$ minor
$\Delta$ of the Jacobian matrix of $\Phi_r$ is nonzero at $x$. The open
set $D(\Delta)\ni x$ is a nonsingular variety, and the differential of
$\Phi_r$ is surjective at each of its closed points. So the restriction
$D(\Delta)\to\mathbb A^M_K$ is a smooth morphism of relative dimension
$N-M$~\cite[III, Proposition~10.4]{Hartshorne}; in particular it is flat,
which is part of the definition of smoothness there, and it is of finite
type, hence open~\cite[Th\'eor\`eme~2.4.6]{EGA42}.
Thus $\Phi_r(D(\Delta))$ contains a Zariski open set $U\ni0$, and for
$T\ne0$ the line $\{\lambda T\}$ meets $U$ in a nonempty open subset of the
line. Such a subset is cofinite and $K$ is infinite, so $\lambda T\in U$
for some $\lambda\ne0$. The fibre of $\Phi_r$ over the closed point
$\lambda T$ of $U$ is a nonempty variety, so it has a $K$-point by the
Nullstellensatz, and rescaling the first factors by $\lambda^{-1}$ writes
$T$ as a sum of $r$ decomposable tensors. Nothing in this argument
depends on the characteristic.
\end{remark}

\begin{proposition}[Transfer to real closed fields]\label{prop:transfer}
Let $n,r\ge1$. If $\MaxR_\RR(n,n,n)\le r$, then $\MaxR_R(n,n,n)\le r$ for
every real closed field $R$, and if $\MaxR_\RR(n,n,n)>r$, then
$\MaxR_R(n,n,n)>r$.
\end{proposition}

\begin{proof}
The statement $\MaxR_F(n,n,n)\le r$ is expressed in the language of
ordered fields by the sentence
\[
  \forall\,T\in F^{n^3}\ \exists\,(a_t,b_t,c_t)_{t=1}^r\in F^{3rn}:\;
  \sum_{t=1}^r a_t\ot b_t\ot c_t=T,
\]
a finite conjunction of polynomial equations with integer coefficients
under the quantifiers. The theory of real closed fields is complete
by the Tarski--Seidenberg theorem~\cite{Tarski,BCR}, so this sentence
holds in $R$ if and only if it holds in $\RR$.
\end{proof}

\begin{lemma}[Monotonicity in the format]\label{lem:monotone}
Let $K$ be a field and $n\le N$. Then
$\MaxR_K(n,n,n)\le\MaxR_K(N,N,N)$.
\end{lemma}

\begin{proof}
Let $\iota\colon K^n\to K^N$ be the inclusion as the first $n$
coordinates and $\pi\colon K^N\to K^n$ the projection onto them. For
$T\in(K^n)^{\ot3}$, write $(\iota\ot\iota\ot\iota)(T)=\sum_{t=1}^r a_t\ot
b_t\ot c_t$ with $r\le\MaxR_K(N,N,N)$; applying $\pi\ot\pi\ot\pi$ gives
$T=\sum_t\pi a_t\ot\pi b_t\ot\pi c_t$.
\end{proof}

\section{The bilinear block family and its cancellation}\label{sec:family}

Fix $m\ge1$ and put
\[
  A=B=C=K^{3m}=\bigoplus_{i=0}^{m-1}K^3 .
\]
We write $A_i$, $B_i$, $C_i$ for the $i$-th summand and
$\iota_i\colon K^3\to K^{3m}$ for its inclusion; in each factor the
standard basis of $K^3$ is $e_0,e_1,e_2$. Indices $i,j,k$ run over
$\{0,\dots,m-1\}$, the label $s$ over $\{0,1,2\}$, and $a,b,e$ over
$\{0,1,2\}$.

\begin{definition}[Bilinear block family]\label{def:family}
The \emph{parameters} $\bp$ are
\begin{itemize}
\item scalars $\lambda_j,\mu_i\in K$;
\item vectors $f_{i,s},f'_{i,s},g_{j,s},g'_{j,s}\in K^3$;
\item vectors $p_{0,j},p_{2,j},q_{0,i},q_{1,i}\in C$.
\end{itemize}
Put $p_{1,j}=p_{0,j}$ and $q_{2,i}=q_{1,i}$. The \emph{bilinear block
family} consists of the $3m^2$ \emph{ordinary terms}
\begin{equation}\label{eq:ordinary}
  a_{ijs}=\iota_i\bigl(f_{i,s}+\lambda_jf'_{i,s}\bigr),\qquad
  b_{ijs}=\iota_j\bigl(g_{j,s}+\mu_ig'_{j,s}\bigr),\qquad
  c_{ijs}=p_{s,j}+q_{s,i}.
\end{equation}
\end{definition}

There are $N(m)=12m^2+38m$ scalar parameters, and the coordinates of the
ordinary terms are polynomials in them with integer coefficients. The
first factor of the term $(i,j,s)$ lies in $A_i$ and depends on $j$ only
through $\lambda_j$; the second lies in $B_j$ and depends on $i$ only
through $\mu_i$. The third factor separates into a part that depends on
$(s,j)$ and a part that depends on $(s,i)$, and the two labels $s=0,1$
share the first part while $s=1,2$ share the second. For a vector
$v\in K^{3m}$ write $v^{(j)}_e$ for its coordinate along $\iota_j(e_e)$.

\begin{definition}[Cancellation terms]\label{def:cancel}
For each block $j$ put
\[
  x_{j,e}=\sum_i\sum_{s\in\{0,1\}}b^{(j)}_{ijs,e}\,a_{ijs},\qquad
  X_j=\sum_i a_{ij2},\qquad Y_j=\sum_i\mu_i\,a_{ij2},
\]
where $b^{(j)}_{ijs,e}$ is the $e$-th coordinate of $b_{ijs}$ in $B_j$, and
for each block $i$ put
\[
  y_{i,e}=\sum_j\sum_{s\in\{1,2\}}a^{(i)}_{ijs,e}\,b_{ijs},\qquad
  U_i=\sum_j b_{ij0},\qquad W_i=\sum_j\lambda_j\,b_{ij0}.
\]
The $10m$ \emph{cancellation terms} are
\begin{align*}
  &\bigl(-x_{j,e},\ \iota_j(e_e),\ p_{0,j}\bigr),\quad
  \bigl(-X_j,\ \iota_j(g_{j,2}),\ p_{2,j}\bigr),\quad
  \bigl(-Y_j,\ \iota_j(g'_{j,2}),\ p_{2,j}\bigr)
  &&\text{(the $p$-side, $5$ per block $j$),}\\
  &\bigl(-\iota_i(e_e),\ y_{i,e},\ q_{1,i}\bigr),\quad
  \bigl(-\iota_i(f_{i,0}),\ U_i,\ q_{0,i}\bigr),\quad
  \bigl(-\iota_i(f'_{i,0}),\ W_i,\ q_{0,i}\bigr)
  &&\text{(the $q$-side, $5$ per block $i$).}
\end{align*}
We write $x(\bp)\in(A\times B\times C)^{3m^2+10m}$ for the ordinary terms
followed by the cancellation terms.
\end{definition}

\begin{proposition}[The sum vanishes]\label{prop:residual}
Let $R$ be a commutative ring and let $\bp$ take values in $R$. Then
$\Phi_{3m^2+10m}\bigl(x(\bp)\bigr)=0$.
\end{proposition}

\begin{proof}
Split the third factor of the ordinary terms by trilinearity:
\[
  \sum_{i,j,s}a_{ijs}\ot b_{ijs}\ot c_{ijs}
  =\sum_{j}\sum_{s}\Bigl(\sum_i a_{ijs}\ot b_{ijs}\Bigr)\ot p_{s,j}
  +\sum_{i}\sum_{s}\Bigl(\sum_j a_{ijs}\ot b_{ijs}\Bigr)\ot q_{s,i}.
\]
In the first sum fix $j$. The labels $s=0,1$ have the same third factor
$p_{0,j}$, and $\sum_i\sum_{s\in\{0,1\}}a_{ijs}\ot b_{ijs}$ lies in
$A\ot B_j$; expanding its second factor in the basis $\iota_j(e_e)$ gives
$\sum_e x_{j,e}\ot\iota_j(e_e)$. For $s=2$ expand
$b_{ij2}=\iota_j(g_{j,2})+\mu_i\,\iota_j(g'_{j,2})$, whose parts do not
depend on $i$ apart from the scalar $\mu_i$:
\[
  \sum_i a_{ij2}\ot b_{ij2}=X_j\ot\iota_j(g_{j,2})+Y_j\ot\iota_j(g'_{j,2}).
\]
In the second sum fix $i$. The labels $s=1,2$ share $q_{1,i}$, and
$\sum_j\sum_{s\in\{1,2\}}a_{ijs}\ot b_{ijs}\in A_i\ot B$ equals
$\sum_e\iota_i(e_e)\ot y_{i,e}$. For $s=0$ expand
$a_{ij0}=\iota_i(f_{i,0})+\lambda_j\,\iota_i(f'_{i,0})$:
\[
  \sum_j a_{ij0}\ot b_{ij0}=\iota_i(f_{i,0})\ot U_i
  +\iota_i(f'_{i,0})\ot W_i.
\]
These are exactly the negatives of the cancellation terms. Only ring
operations are used.
\end{proof}

It remains to find parameters at which $x(\bp)$ is regular. Unlike the
approach of appending a decomposition to a regular family, we do not ask
the ordinary terms alone to be regular: some variations of the
cancellation terms are needed.

\section{Splitting the differential into cells}\label{sec:cells}

For $i_0,j_0\in\{0,\dots,m-1\}$ call
\[
  \cell_{i_0j_0}=A_{i_0}\ot B_{j_0}\ot C\;\cong\;K^{27m}
\]
a \emph{cell}. The tensor space is the direct sum of the $m^2$ cells.
The ordinary term $(i,j,s)$ has \emph{position} $(i,j)$: its first factor
lies in $A_i$ and its second in $B_j$, whatever the values of the
parameters. The $p$-side cancellation terms of block $j$ have their second
factor in $B_j$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm]
  \def\io{2} \def\jo{4}
  \foreach \i in {0,...,5} \foreach \j in {0,...,5}
    \draw[slate!35, line width=0.4pt] (\j,-\i) rectangle (\j+1,-\i-1);
  \foreach \j in {0,...,5}
    \fill[sage!35] (\j,-\io) rectangle (\j+1,-\io-1);
  \foreach \i in {0,...,5}
    \fill[slate!25] (\jo,-\i) rectangle (\jo+1,-\i-1);
  \fill[copper!70] (\jo,-\io) rectangle (\jo+1,-\io-1);
  \fill[crimson!30] (\jo,-6.25) rectangle (\jo+1,-6.85);
  \foreach \i in {0,...,5} \foreach \j in {0,...,5}
    \draw[slate!60, line width=0.4pt] (\j,-\i) rectangle (\j+1,-\i-1);
  \draw[slate!60, line width=0.4pt] (\jo,-6.25) rectangle (\jo+1,-6.85);
  \foreach \j in {0,...,5}
    \node[font=\scriptsize, text=slate] at (\j+0.5,0.45) {$\j$};
  \foreach \i in {0,...,5}
    \node[font=\scriptsize, text=slate] at (-0.45,-\i-0.5) {$\i$};
  \node[font=\footnotesize, text=slate] at (3,1.25) {block $j$ of $B$};
  \node[font=\footnotesize, text=slate, rotate=90] at (-1.25,-3) {block $i$ of $A$};
  \begin{scope}[font=\footnotesize, anchor=west, shift={(7.2,0)}]
    \fill[copper!70] (0,-0.75) rectangle (0.5,-0.25);
    \node at (0.65,-0.5) {position $(i_0,j_0)$: mode $3$};
    \fill[sage!35] (0,-1.75) rectangle (0.5,-1.25);
    \node at (0.65,-1.5) {row $i_0$: mode $2$, $\dot b\in B_{j_0}$};
    \fill[slate!25] (0,-2.75) rectangle (0.5,-2.25);
    \node at (0.65,-2.5) {column $j_0$: mode $1$, $\dot a\in A_{i_0}$};
    \fill[crimson!30] (0,-3.75) rectangle (0.5,-3.25);
    \node at (0.65,-3.5) {$p$-side cancellation terms of $j_0$: mode $1$};
    \node[text width=6.4cm, anchor=north west] at (0,-4.3)
      {Each square is a position $(i,j)$, carrying the ordinary terms
       $(i,j,s)$. The strip below column $j_0$ stands for the five
       cancellation terms with second factor in $B_{j_0}$.};
  \end{scope}
\end{tikzpicture}
\caption{The terms whose variations are used in the cell
$\cell_{i_0j_0}=A_{i_0}\ot B_{j_0}\ot C$, here for $m=6$ and
$(i_0,j_0)=(2,4)$ (Lemma~\ref{lem:cells}). Third-factor variations come
from the terms at position $(i_0,j_0)$, first-factor variations from the
terms in column $j_0$ and from the $p$-side cancellation terms of block
$j_0$, second-factor variations from the terms in row $i_0$.}
\label{fig:cells}
\end{figure}

\begin{lemma}[Cell decomposition]\label{lem:cells}
Let $\bp$ be parameters over a field $K$. For each cell let
$J_{i_0j_0}(\bp)$ be the matrix, with rows indexed by a basis of
$\cell_{i_0j_0}$, whose columns are the following vectors:
\begin{enumerate}
\item \emph{third factor}: $a_{i_0j_0s}\ot b_{i_0j_0s}\ot\iota_k(e_c)$ for
  every $s$, $k$ and $c$;
\item \emph{first factor}: $\iota_{i_0}(e_a)\ot b_{kj_0s}\ot c_{kj_0s}$ for
  every $k$, $s$ and $a$;
\item \emph{second factor}: $a_{i_0ks}\ot\iota_{j_0}(e_b)\ot c_{i_0ks}$
  for every $k$, $s$ and $b$;
\item \emph{cancellation terms}: $\iota_{i_0}(e_a)\ot\iota_{j_0}(e_e)\ot
  p_{0,j_0}$, $\iota_{i_0}(e_a)\ot\iota_{j_0}(g_{j_0,2})\ot p_{2,j_0}$ and
  $\iota_{i_0}(e_a)\ot\iota_{j_0}(g'_{j_0,2})\ot p_{2,j_0}$ for every $a$
  and $e$.
\end{enumerate}
If every $J_{i_0j_0}(\bp)$ has rank $27m$, then $x(\bp)$ is a regular
decomposition of zero of length $3m^2+10m$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:residual} the sum is zero. Each listed vector is
the image under~\eqref{eq:differential} of an \emph{elementary variation}:
one term of $x(\bp)$ is varied in one factor in the direction of one basis
vector, and all other variations are zero. In \textup{(i)} the ordinary
term $(i_0,j_0,s)$ is varied in its third factor; in \textup{(ii)} the
term $(k,j_0,s)$ in its first factor in the direction $\iota_{i_0}(e_a)$;
in \textup{(iii)} the term $(i_0,k,s)$ in its second factor; and in
\textup{(iv)} the $p$-side cancellation terms of block $j_0$ in their
first factor in the direction $\iota_{i_0}(e_a)$. Each vector lies in
$\cell_{i_0j_0}$, since $b_{kj_0s}$ and the second factors of the
$p$-side cancellation terms of block $j_0$ lie in $B_{j_0}$, and $a_{i_0ks}$
lies in $A_{i_0}$. So the image of $d\Phi|_{x(\bp)}$ contains the column
span of $J_{i_0j_0}(\bp)$, which is all of $\cell_{i_0j_0}$ when the
rank is $27m$. The cells span the tensor space.
\end{proof}

The other variations of the cancellation terms do not lie in a single
cell in general, and we do not use them.

\section{Specialization for one cell}\label{sec:special}

Fix a cell $(i_0,j_0)$ and let $S=\{i_0,j_0\}$, so $|S|\in\{1,2\}$. The
$m-|S|$ blocks outside $S$ are grouped as follows. If $m-|S|$ is odd, let
$k^\ast$ be the least index outside $S$ and $S^+=S\cup\{k^\ast\}$;
otherwise $S^+=S$. The blocks outside $S^+$, in increasing order, are
split into consecutive \emph{pairs} $\{k_1,k_2\}$ with $k_1<k_2$. For a
set $T$ of blocks put $C_T=\bigoplus_{k\in T}C_k$, identified with
$K^{3|T|}$ by listing the blocks of $T$ in the order $i_0,j_0,k^\ast$ for
$T=S^+$ and $k_1,k_2$ for a pair. There are four \emph{cases}, according to
whether $i_0=j_0$ and whether $S^+\ne S$:
\[
  D:\ S^+=\{i_0\},\qquad B:\ S^+=\{i_0,j_0\},\qquad
  D^+:\ S^+=\{i_0,k^\ast\},\qquad B^+:\ S^+=\{i_0,j_0,k^\ast\}.
\]
The constant data are the integer matrices
\begin{equation}\label{eq:constants}
  F'=\begin{pmatrix}1&1&1\\1&0&0\\1&1&0\end{pmatrix},\qquad
  G'=\begin{pmatrix}0&1&1\\1&0&0\\1&0&0\end{pmatrix},
\end{equation}
with rows $f'_s$ and $g'_s$, counted from $0$, and a few fixed
$\{0,1\}$-vectors, one set for each case and one for pairs. These vectors
are listed in the companion data file seeds10b.json, from which
the formalization generates the same seeds.

We define parameters $\bp^{(i_0j_0)}$ with integer values. Parameters not
mentioned are zero.
\begin{enumerate}
\item $\lambda_{j_0}=\mu_{i_0}=0$. If $i_0\ne j_0$, then
  $\lambda_{i_0}=\mu_{j_0}=1$. In case $D^+$, $\lambda_{k^\ast}=\mu_{k^\ast}=1$,
  and in case $B^+$, $\lambda_{k^\ast}=\mu_{k^\ast}=-1$. For each pair,
  $\lambda_{k_1}=\mu_{k_1}=1$ and $\lambda_{k_2}=\mu_{k_2}=2$.
\item $f_{i_0,s}=e_s$, $f'_{i_0,s}=f'_s$, $g_{j_0,s}=e_s$ and
  $g'_{j_0,s}=g'_s$ for every $s$.
\item For $k\in S^+$ the vectors $p_{0,k},p_{2,k},q_{0,k},q_{1,k}$ lie in
  $C_{S^+}$ and are the fixed vectors of the case at hand.
  For $k$ in a pair $\{k_1,k_2\}$ they lie in $C_{\{k_1,k_2\}}$ and are
  the fixed vectors for pairs.
\end{enumerate}
With these values the ordinary terms that enter the columns used below
are
\begin{equation}\label{eq:specialized}
\begin{gathered}
  a_{i_0j_0s}=\iota_{i_0}(e_s),\qquad b_{i_0j_0s}=\iota_{j_0}(e_s),\\
  b_{kj_0s}=\iota_{j_0}(e_s+\mu_kg'_s),\qquad
  a_{i_0ks}=\iota_{i_0}(e_s+\lambda_kf'_s),
\end{gathered}
\end{equation}
because $\lambda_{j_0}=\mu_{i_0}=0$. Moreover $g_{j_0,2}=e_2$ and
$g'_{j_0,2}=g'_2=e_0$, and every vector $p_{s,k}$ and $q_{s,k}$ with
$k\in S^+$ lies in $C_{S^+}$, while for $k$ in a pair $U$ it lies in $C_U$.

\paragraph{The selected columns.}
We choose $27m$ columns of $J_{i_0j_0}$ in groups, naming each column by
the term, the factor and the basis vector varied, so that the choice does
not depend on the parameters.

The \emph{special group} consists of $27|S^+|$ columns of four kinds:
\textup{(a)} third-factor variations $a_{i_0j_0s}\ot b_{i_0j_0s}\ot
\iota_k(e_c)$ with $k\in S^+$; \textup{(b)} first-factor variations
$\iota_{i_0}(e_a)\ot b_{kj_0s}\ot c_{kj_0s}$ with $k\in S^+$;
\textup{(c)} second-factor variations $a_{i_0ks}\ot\iota_{j_0}(e_b)\ot
c_{i_0ks}$ with $k\in S^+$; and \textup{(d)} six cancellation-term columns
of Lemma~\ref{lem:cells}\textup{(iv)}, with third factor $p_{0,j_0}$ or
$p_{2,j_0}$. The choice depends only on the case; it omits the six
variations of (b) and (c) that are redundant because $e_s\ot e_s\ot c$
varies inside its own third-factor variations, and it is listed with the
data.

For each pair $U=\{k_1,k_2\}$ the \emph{pair group} has $54$ columns:
\begin{enumerate}
\item[(a)] the third-factor variations $a_{i_0j_0s}\ot b_{i_0j_0s}\ot
  \iota_k(e_c)$ for all $s,c$ and $k\in U$;
\item[(b)] the first-factor variations $\iota_{i_0}(e_a)\ot b_{kj_0s}\ot
  c_{kj_0s}$ for $k\in U$ and all $s,a$;
\item[(c)] the second-factor variations $a_{i_0ks}\ot\iota_{j_0}(e_b)\ot
  c_{i_0ks}$ for $k\in U$ and all $s,b$.
\end{enumerate}
The groups use distinct columns of $J_{i_0j_0}$: they vary different
terms, or the same term $(i_0,j_0,s)$ in the third factor along different
blocks of $C$. Together they have $27|S^+|+54\cdot(m-|S^+|)/2=27m$
columns. Call this set $\Sigma_{i_0j_0}$.

\begin{definition}[The five seed matrices]\label{def:seeds}
\begin{enumerate}
\item The \emph{pair seed} $M_2$ is the $54\times54$ matrix whose columns
  are the coordinate vectors in $K^3\ot K^3\ot K^6$ of
  \[
    e_s\ot e_s\ot e_c,\qquad
    e_a\ot(e_s+\mu_{k}g'_s)\ot q_{s,k},\qquad
    (e_s+\lambda_{k}f'_s)\ot e_b\ot p_{s,k},
  \]
  for $s,a,b\in\{0,1,2\}$, $c\in\{0,\dots,5\}$ and $k\in\{k_1,k_2\}$, with
  $\lambda,\mu$ and the vectors $p_{s,k},q_{s,k}\in K^6$ of the pair data.
\item For each of the cases $D,B,D^+,B^+$, the \emph{special seed}
  $M_D,M_B,M_{D^+},M_{B^+}$ is the matrix of the columns of the special
  group, at the parameters $\bp^{(i_0j_0)}$, restricted to the rows of
  $A_{i_0}\ot B_{j_0}\ot C_{S^+}\cong K^3\ot K^3\ot K^{3|S^+|}$. Its size is
  $27|S^+|$, that is $27$, $54$, $54$ and $81$.
\end{enumerate}
\end{definition}

By~\eqref{eq:specialized}, the entries of a special seed are determined by
$F'$, $G'$, the values of $\lambda_k,\mu_k$ for $k\in S^+$ and the vectors
of its case. They do not depend on $m$ or on the
positions of $i_0,j_0,k^\ast$, so each special seed is one fixed integer
matrix.

\begin{lemma}[Seeds]\label{lem:seeds}
Up to sign,
\[
  \det M_D=1,\quad \det M_B=1,\quad \det M_{D^+}=32,\quad
  \det M_{B^+}=128,\quad \det M_2=256 .
\]
In particular all five are nonsingular over every field of characteristic
different from~$2$.
\end{lemma}

\begin{proof}
A finite computation of five integer determinants. The formalization
checks the same matrices independently, as eliminations over~$\ZZ$.
\end{proof}

\begin{proposition}[A nonsingular minor for every cell]\label{prop:cell}
For every $m\ge1$ and every cell $(i_0,j_0)$,
\[
  \det J_{i_0j_0}\bigl(\bp^{(i_0j_0)}\bigr)_{\Sigma_{i_0j_0}}
  =\pm\det(M_{S^+})\cdot(\det M_2)^{(m-|S^+|)/2},
\]
where $M_{S^+}$ is the special seed of the case of $(i_0,j_0)$. In
particular this determinant is $\pm2^e$ for some $e\ge0$.
\end{proposition}

\begin{proof}
Order the rows of $J_{i_0j_0}$, which are indexed by a basis of
$A_{i_0}\ot B_{j_0}\ot C$, by the decomposition
\[
  \cell_{i_0j_0}=\bigl(A_{i_0}\ot B_{j_0}\ot C_{S^+}\bigr)\oplus
  \bigoplus_{U}\bigl(A_{i_0}\ot B_{j_0}\ot C_U\bigr),
\]
with the $27|S^+|$ rows of $C_{S^+}$ first and the pairs $U$ after them.
Order the columns as the special group followed by the pair groups.

\emph{Special group.} Every third factor that occurs in its columns lies
in $C_{S^+}$: in (a) it is $\iota_k(e_c)$ with $k\in S^+$; in (b) it is
$c_{kj_0s}=p_{s,j_0}+q_{s,k}$ and in (c) it is $c_{i_0ks}=p_{s,k}+q_{s,i_0}$,
with $j_0,k,i_0\in S^+$; and in (d) it is $p_{0,j_0}$ or $p_{2,j_0}$.
Hence these columns vanish on the rows of $C_U$ for every pair $U$, and on
the rows of $C_{S^+}$ they form $M_{S^+}$ by definition.

\emph{Pair group $U$.} In (a) the third factor is $\iota_k(e_c)$ with
$k\in U$. In (b) it is $p_{s,j_0}+q_{s,k}$ with $p_{s,j_0}\in C_{S^+}$ and
$q_{s,k}\in C_U$, and by~\eqref{eq:specialized} the second factor is
$\iota_{j_0}(e_s+\mu_kg'_s)$. In (c) it is $p_{s,k}+q_{s,i_0}$ with
$p_{s,k}\in C_U$ and $q_{s,i_0}\in C_{S^+}$, and the first factor is
$\iota_{i_0}(e_s+\lambda_kf'_s)$. So the columns of group $U$ vanish on
the rows of $C_{U'}$ for every pair $U'\ne U$, and on the rows of $C_U$
they are, in the identification $A_{i_0}\ot B_{j_0}\ot C_U\cong
K^3\ot K^3\ot K^6$, exactly the columns of $M_2$ in
Definition~\ref{def:seeds}\textup{(i)}. Their entries on the rows of
$C_{S^+}$ are not needed.

With rows and columns ordered in this way, the selected submatrix is
\[
  \begin{pmatrix}
    M_{S^+} & \ast & \ast & \cdots & \ast\\
    0 & M_2 & 0 & \cdots & 0\\
    0 & 0 & M_2 & \cdots & 0\\
    \vdots & \vdots & \vdots & \ddots & \vdots\\
    0 & 0 & 0 & \cdots & M_2
  \end{pmatrix},
\]
which is block upper triangular. Its determinant is
$\det M_{S^+}\cdot(\det M_2)^{(m-|S^+|)/2}$, and reordering rows and
columns changes only the sign. The last assertion follows from
Lemma~\ref{lem:seeds}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
  \def\s{2}
  \fill[copper!55] (0,0) rectangle (2*\s,-2*\s);
  \fill[slate!15] (2*\s,0) rectangle (10,-2*\s);
  \foreach \k in {0,1,2} {
    \fill[sage!45] (2*\s+2*\k,-2*\s-2*\k) rectangle (2*\s+2*\k+2,-2*\s-2*\k-2);
  }
  \draw[slate, line width=0.6pt] (0,0) rectangle (10,-10);
  \node[font=\small] at (\s,-\s) {$M_{S^+}$};
  \node[font=\small, text=slate] at (7,-\s) {$\ast$};
  \foreach \k in {0,1,2}
    \node[font=\small] at (2*\s+2*\k+1,-2*\s-2*\k-1) {$M_2$};
  \node[font=\large, text=slate!70] at (5.2,-8.3) {$0$};
  \draw[decorate, decoration={brace, amplitude=4pt}, slate]
    (-0.3,-2*\s) -- (-0.3,0) node[midway, left=5pt, font=\footnotesize] {$C_{S^+}$};
  \foreach \k/\l in {0/U_1,1/U_2,2/U_3}
    \node[font=\footnotesize, text=slate, anchor=east] at (-0.2,-2*\s-2*\k-1) {$C_{\l}$};
  \node[font=\footnotesize, text=slate, anchor=south] at (\s,0.1) {special};
  \foreach \k/\l in {0/U_1,1/U_2,2/U_3}
    \node[font=\footnotesize, text=slate, anchor=south] at (2*\s+2*\k+1,0.1) {$\l$};
\end{tikzpicture}
\caption{The selected minor of $J_{i_0j_0}$ at the specialization of
Proposition~\ref{prop:cell}, for three pairs $U_1,U_2,U_3$ of blocks
outside $S^+$. The special columns live on $C_{S^+}$ alone. The columns of
pair group $U$ reach $C_{S^+}$, through $p_{s,j_0}$ and $q_{s,i_0}$, and
$C_U$, where they form the pair seed $M_2$; they vanish on every other
$C_{U'}$.}
\label{fig:triangular}
\end{figure}

For $m=1$ the only cell is in case $D$, and for $m=2$ the diagonal cells
are in case $D^+$ and the others in case $B$; there are no pairs, and the
empty products equal $1$. For $m=3$ the off-diagonal cells are in case
$B^+$. In general the diagonal cells are in case $D$ or $D^+$ as $m$ is
odd or even, and the off-diagonal cells in case $B$ or $B^+$ as $m$ is
even or odd.

\section{Proof of the main theorems}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Let $\ZZ[\bp]$ be the polynomial ring in the $N(m)$ parameters. For each
cell let
\[
  P_{i_0j_0}=\det J_{i_0j_0}(\bp)_{\Sigma_{i_0j_0}}\in\ZZ[\bp],
\]
which makes sense because the entries of $J_{i_0j_0}(\bp)$ are integer
polynomials in $\bp$ and $\Sigma_{i_0j_0}$ does not depend on $\bp$. Let
$P=\prod_{i_0,j_0}P_{i_0j_0}$.

Let $\FF$ be the prime field of $K$, of characteristic $0$ or an odd
prime $\ell$. Reduction $\ZZ\to\FF$ commutes with evaluation at the
integer point $\bp^{(i_0j_0)}$, so by Proposition~\ref{prop:cell} the image
of $P_{i_0j_0}$ in $\FF[\bp]$ takes the value $\pm2^{e}$ at that point, which
is nonzero in $\FF$ because $\ell\ne2$. Hence every $P_{i_0j_0}$ is nonzero
in $\FF[\bp]$, and so is $P$, as $\FF[\bp]$ is an integral domain.
A nonzero polynomial over an infinite field does not vanish identically on
the field~\cite[Lemma~2.1]{Alon}, so there is $\bp^\ast\in K^{N(m)}$ with
$P(\bp^\ast)\ne0$; in characteristic zero $\bp^\ast$ can be taken in
$\ZZ^{N(m)}$, since $\ZZ$ is infinite. At $\bp^\ast$ every $J_{i_0j_0}$ has a
nonzero $27m\times27m$ minor, so $x(\bp^\ast)$ is a regular decomposition
of zero of length $3m^2+10m$ by Lemma~\ref{lem:cells}. Its first $3m^2$
terms are the ordinary terms, and by Proposition~\ref{prop:residual} their
sum is the sum of the negatives of the $10m$ cancellation terms.
\end{proof}

The separate specializations $\bp^{(i_0j_0)}$ do not need to agree: each
only shows that one polynomial is nonzero, and a single generic point
serves all $m^2$ cells.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Upper bound.} Let $n\ge1$ and $m=\lceil n/3\rceil$,
so $n\le3m\le n+2$. If $K$ is $\RR$ or algebraically closed of
characteristic different from~$2$, Theorem~\ref{thm:family} gives a regular
decomposition of zero of length $3m^2+10m$ in $K^{3m}\ot K^{3m}\ot K^{3m}$,
and Theorem~\ref{thm:bm} gives $\MaxR_K(3m,3m,3m)\le3m^2+10m$. If $K$ is
real closed, Proposition~\ref{prop:transfer} transfers this bound from
$\RR$. Lemma~\ref{lem:monotone} gives $\MaxR_K(n,n,n)\le3m^2+10m$, and
\[
  3m^2+10m=\frac{(3m)^2}{3}+\frac{10}{3}(3m)
  \le\frac{(n+2)^2}{3}+\frac{10(n+2)}{3}
  =\frac{n^2}{3}+\frac{14}{3}n+8 .
\]

\emph{Lower bound.} For $K=\RR$ and $K$ algebraically closed this
is~\eqref{eq:count}: the sums of $r$ decomposable tensors form the image of
finitely many polynomial maps from $K^{r(3n-2)}$, normalizing one nonzero
coordinate of the first two factors of each term, so they cannot exhaust
$K^{n^3}$ when $r(3n-2)<n^3$~\cite[(4.1)]{BM}. Proposition~\ref{prop:transfer}
transfers it to real closed fields. Finally
\[
  \frac{n^3}{3n-2}=\frac{n^2}{3}+\frac{2n}{9}+\frac{4}{27}
  +\frac{8}{27(3n-2)}>\frac{n^2}{3}+\frac{2n}{9},
\]
which gives the two-sided estimate.
\end{proof}

\begin{remark}[Variants]\label{rem:variants}
Without the shared vectors, that is with independent $p_{s,j}$ and
$q_{s,i}$ for all three labels, the same collapse gives $12m$ cancellation
terms. In that version the ordinary terms are not regular by themselves
near the diagonal cells, and the first construction we found adds $2m$
\emph{diagonal terms} $\bigl(\iota_i(u_{i,t}),\iota_i(v_{i,t}),w_{i,t}\bigr)$,
$t\in\{0,1\}$, kept as their own cancellation terms. The resulting family
of $3m^2+2m$ terms is regular by itself, with special seeds of
determinants $\pm1$ and $\pm256$ and a single-block seed of determinant
$\pm8$ in place of $M_2$, and its sum is a sum of $14m$ decomposable
tensors. This gives $3m^2+16m\le n^2/3+20n/3+12$ in the same generality
as Theorem~\ref{thm:main}. With
the shared vectors of Definition~\ref{def:family} a single block outside
$S$ never gives a nonsingular seed, which is why the blocks are grouped
into pairs with distinct values of $\lambda$ and of $\mu$.
\end{remark}

\begin{remark}[Fields of characteristic two]\label{rem:char2}
The proof uses characteristic different from two only through the
determinants $32$, $128$ and $256$. Computations accompanying this work
indicate a variant with one diagonal term per block, of length
$3m^2+13m$ for $m\ge2$, whose seeds all have determinant $\pm1$; it would
extend the linear bound to characteristic two. We do not give it here.
\end{remark}

\section{Sharper coefficients by calculation}\label{sec:crossed}

Theorem~\ref{thm:crossed} is proved in Appendices~\ref{app:general}
(part~\textup{(i)}) and~\ref{app:crossed} (parts~\textup{(ii)}
and~\textup{(iii)}). Here we
explain the two ideas behind it. In both, the cell argument of
Sections~\ref{sec:cells}--\ref{sec:proof} applies unchanged; what changes
is the local data, and with it the finite set of integer matrices whose
nonsingularity has to be checked.

\paragraph{Blocks of dimension two.}
For $n=3m+1$ and $n=3m+2$, Theorem~\ref{thm:main} pads the format to
$3\lceil n/3\rceil$, which costs about $4n/3$ terms. Part~\textup{(i)} of
Theorem~\ref{thm:crossed} instead writes $n=3m+2t$ with $t\in\{0,1,2\}$ and
splits each factor into $m$ blocks of dimension three and $t$ blocks of
dimension two. A position that involves a block of dimension two carries
only the labels $0$ and $2$, which lie in different sharing groups on both
sides. Such a block costs $2+2=4$ cancellation terms on each side instead
of five, and the length is $3m^2+2\bigl((m+t)^2-m^2\bigr)+2(5m+4t)=L(n)$.
The cells now come in six types, and the triangular argument of
Proposition~\ref{prop:cell} needs $28$ seeds, six unit seeds and $22$
special seeds of sizes $8$ to $117$, given in the companion file
seeds\_mixed.json. Their determinants are nonzero integers whose
prime factors are $2$, $3$, $5$, $7$, $23$, $29$, $71$, $4561$, $12451$ and
$314693$; this is a finite computation, which the formalization repeats.

\paragraph{Crossed subspaces.}
The coefficient $10/3$ comes from the cost of the cancellation: in the
family of Section~\ref{sec:family} each block pays five terms on each side.
Parts~\textup{(ii)} and~\textup{(iii)} of Theorem~\ref{thm:crossed} lower
this cost by sharing more.

Split each factor into blocks of dimension $d$. In each block $A_i$ choose
$g$ two-dimensional subspaces $A_{i,q}$, $1\le q\le g$, and in each block
$B_j$ two-dimensional subspaces $B_{j,p}$, $1\le p\le g$. The labels are
a set $E$ of pairs $(p,q)$. The ordinary term $(i,j,s)$ with $s=(p,q)\in E$
has
\[
  a_{ijs}\in A_{i,q},\qquad b_{ijs}\in B_{j,p},\qquad
  c_{ijs}=y_{j,p}+z_{i,q},
\]
with shared vectors $y_{j,p},z_{i,q}\in C$ and free coordinates of
$a_{ijs}$ and $b_{ijs}$ in the two-dimensional subspaces. As in
Proposition~\ref{prop:residual}, the part of the sum along $y_{j,p}$
collapses to two decomposable terms, one for each basis vector of
$B_{j,p}$, and the part along $z_{i,q}$ to two terms. So the cancellation
costs $4g$ terms per block, and for $n=dm$ the length is
$|E|\,m^2+4g\,m$. The leading term is $n^2/3$ when $|E|=d^2/3$.

\paragraph{The counting.}
The cell argument of Sections~\ref{sec:cells}--\ref{sec:proof} applies
unchanged, but the local matrices become large: an interior matrix has
order $d^3$. Rank computations indicate that a pair $(p,q)$ can carry at
most one label before the interior matrix becomes singular, so
$d^2/3=|E|\le g^2$, and the coefficient $4g/d$ is at least $4/\sqrt3\approx
2.309$. Two choices come close:
\begin{itemize}
\item $d=12$, $g=7$: $48$ of the $49$ pairs, cost $28$ per block, coefficient
  $28/12=7/3$;
\item $d=45$, $g=26$: $675$ of the $676$ pairs, cost $104$ per block,
  coefficient $104/45\approx2.311$.
\end{itemize}
For $d=12$ the local matrices have order $1\,728$ and $3\,456$, for $d=45$
order $91\,125$. Their nonsingularity at integer points found by computer
search was established by exact computation, for $d=45$ independently
modulo two primes. Boundary blocks of dimensions $3$, $5$ and $7$ handle
$n$ not divisible by $d$, at the cost of the additive constants in
Theorem~\ref{thm:crossed}.

\section{Limits of the method}\label{sec:limits}

This section proves two limits on regular decompositions of zero. The first
holds for every family and shows that the method cannot give a linear
coefficient below $11/9$. The second concerns unions of blocks, the shape of
the constructions of~\cite{BM}, and shows that they cannot give an error
term below the order $n^{3/2}$; this is why a new construction is needed.
Both hold over every field.

Throughout this section a \emph{family} of length $r$ in format $(a,b,c)$ is
a point $x=(u_t,v_t,w_t)_{t=1}^r$ of $(K^a\times K^b\times K^c)^r$; factors
may be zero. Its \emph{tangent space} is the image of the differential of
$\Phi_r$ at $x$,
\[
  \mathcal T(x)=\mathcal T_1(x)+\mathcal T_2(x)+\mathcal T_3(x),\qquad
  \mathcal T_1(x)=\sum_tK^a\ot v_t\ot w_t,
\]
with $\mathcal T_2,\mathcal T_3$ defined in the same way. The \emph{pair spans}
are $\mathcal S_1(x)=\langle v_t\ot w_t\rangle\subseteq K^b\ot K^c$,
$\mathcal S_2(x)=\langle u_t\ot w_t\rangle$ and
$\mathcal S_3(x)=\langle u_t\ot v_t\rangle$, with dimensions $s_i(x)$, and
the \emph{term span} is $\mathcal Z(x)=\langle u_t\ot v_t\ot w_t\rangle$.
Thus $\dim\mathcal T_1(x)=a\,s_1(x)$, $\dim\mathcal T_2(x)=b\,s_2(x)$ and
$\dim\mathcal T_3(x)=c\,s_3(x)$.

\begin{lemma}[Three counts]\label{lem:counts}
Let $x=(u_t,v_t,w_t)_{t=1}^r$ be a family in format $(a,b,c)$.
\begin{enumerate}
\item If $\mathcal T(x)=K^a\ot K^b\ot K^c$, then
  $abc+2\dim\mathcal Z(x)\le a\,s_1(x)+b\,s_2(x)+c\,s_3(x)$.
\item If $\Phi_r(x)=0$, then
  $s_1(x)+\dim\langle u_1,\dots,u_r\rangle\le r$, and likewise for the
  other two modes.
\item If no factor of $x$ is zero, then
  $\dim\mathcal Z(x)\ge\max\{s_1(x),s_2(x),s_3(x)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Every term lies in $\mathcal T_1(x)\cap\mathcal T_2(x)\cap\mathcal T_3(x)$.
By the dimension formula for sums of subspaces,
\[
  \dim\mathcal T(x)=\sum_i\dim\mathcal T_i(x)
  -\dim\bigl(\mathcal T_1\cap\mathcal T_2\bigr)
  -\dim\bigl((\mathcal T_1+\mathcal T_2)\cap\mathcal T_3\bigr),
\]
and both intersections contain $\mathcal Z(x)$.

(ii) Let $M$ be the $r\times a$ matrix with rows $u_t$ and $N$ the
$r\times bc$ matrix with rows $v_t\ot w_t$. Then $\Phi_r(x)=0$ says
$M^{\mathsf T}N=0$, so the columns of $N$ lie in the kernel of
$M^{\mathsf T}$ and $s_1(x)=\operatorname{rk}N\le r-\operatorname{rk}M$.

(iii) Choose $t_1,\dots,t_s$, $s=s_1(x)$, with $v_{t_j}\ot w_{t_j}$
independent. If $\sum_j\gamma_ju_{t_j}\ot v_{t_j}\ot w_{t_j}=0$, this
independence gives $\gamma_ju_{t_j}=0$, so $\gamma_j=0$ as $u_{t_j}\ne0$.
\end{proof}

\begin{theorem}[Lower bound for regular decompositions of zero]\label{thm:lower}
Let $K$ be a field and $2\le a\le b\le c$. Every regular decomposition of
zero of length $r$ in $K^a\ot K^b\ot K^c$ satisfies
\begin{equation}\label{eq:lower}
  r\ge ab\qquad\text{or}\qquad
  (a+b+c-2)\,r\;\ge\;abc+a^2+b^2+c^2-2a .
\end{equation}
In particular every regular decomposition of zero in $K^n\ot K^n\ot K^n$,
$n\ge2$, has length at least
\begin{equation}\label{eq:floor}
  \lb(n):=n+\Bigl\lceil\frac{n^3}{3n-2}\Bigr\rceil
  =\frac{n^2}{3}+\frac{11}{9}\,n+O(1).
\end{equation}
\end{theorem}

The alternative $r\ge ab$ cannot be omitted: the $ab$ terms
$(e_i,e_j,0)$ are a regular decomposition of zero, since each term is zero
and $\sum_{i,j}e_i\ot e_j\ot K^c$ is the whole space.

\begin{proof}
Let $x$ be a regular decomposition of zero with $r<ab$. Split the indices
into
\begin{align*}
  I&=\{t:u_t,v_t,w_t\ne0\}, & J_1&=\{t:u_t=0\},\\
  J_2&=\{t:u_t\ne0,\,v_t=0\}, & J_3&=\{t:u_t,v_t\ne0,\,w_t=0\},
\end{align*}
of sizes $q,r_1,r_2,r_3$, and let $y$ be the family of the terms in $I$.
Then $\Phi(y)=0$ and $\mathcal Z(y)=\mathcal Z(x)$. Let $A,B,C$ be the
dimensions of the spans of the first, second and third factors of $y$, and
put $s_i=s_i(y)$, $z=\dim\mathcal Z(y)$.

\emph{Step 1.} Lemma~\ref{lem:counts}\,(ii) and (iii) for $y$ give
\begin{equation}\label{eq:step1}
  s_1+A\le q,\qquad s_2+B\le q,\qquad s_3+C\le q,\qquad s_1\le z .
\end{equation}

\emph{Step 2.} A product $v_t\ot w_t$ with $t\notin I$ is nonzero only for
$t\in J_1$, a product $u_t\ot w_t$ only for $t\in J_2$, and $u_t\ot v_t$
only for $t\in J_3$. So $s_i(x)\le s_i+r_i$, and
Lemma~\ref{lem:counts}\,(i) gives
\begin{equation}\label{eq:step2}
  abc+2z\le a(s_1+r_1)+b(s_2+r_2)+c(s_3+r_3).
\end{equation}
If $I$ were empty, this would give $abc\le cr<abc$; so $A,B,C\ge1$.

\emph{Step 3.} We claim
\begin{equation}\label{eq:step3}
  a(a-A)\le(a-1)(r_2+r_3),\qquad
  b(b-B)\le(b-1)(r_1+r_3),\qquad
  c(c-C)\le(c-1)(r_1+r_2).
\end{equation}
For the first, let $d=a-A\ge1$ (otherwise there is nothing to prove), so
$d\le a-1$. Let $\pi\colon K^a\to K^d$ be a surjection whose kernel is the
span of the first factors of $y$, and $x'=(\pi u_t,v_t,w_t)_t$. Its tangent
space is $(\pi\ot1\ot1)\mathcal T(x)$, so $x'$ is regular. Since $\pi u_t=0$
for $t\in I\cup J_1$, we have $s_2(x')\le r_2$, $s_3(x')\le r_3$ and
$s_1(x')=s_1(x)\le s_1+r_1$. Lemma~\ref{lem:counts}\,(i) for $x'$, without
the term span, and $b\le c$ give $dbc\le d(s_1+r_1)+cP$ with $P=r_2+r_3$.
By~\eqref{eq:step1}, $s_1+r_1\le q-A+r_1=r-a+d-P$, hence
\[
  d\,g\le(c-d)P,\qquad g:=bc-r+a-d\ge b(c-a)+a-d+1>0,
\]
using $r\le ab-1$. Moreover
$(a-1)g-a(c-d)\ge(ab-a-b)(c-a)+d-1\ge0$, as $ab-a-b=(a-1)(b-1)-1\ge0$.
Thus $adg\le a(c-d)P\le(a-1)gP$, and dividing by $g$ gives the claim. For
the second inequality the same argument with the first two modes exchanged
gives $dg\le(c-d)P$ with $d=b-B$, $P=r_1+r_3$, $g=ac-r+b-d\ge a(c-b)+b-d+1$,
and $(b-1)g-b(c-d)\ge(ab-a-b)(c-b)+d-1\ge0$. For the third, $d=c-C$ gives
$dg\le(b-d)P$ with $P=r_1+r_2$ and $g=ab-r+c-d\ge c-d+1$; then $b>d$, and
$(c-1)g-c(b-d)\ge c(c-b)+d-1\ge0$.

\emph{Step 4.} Adding the three inequalities~\eqref{eq:step3} gives
\[
  a(a-A)+b(b-B)+c(c-C)+ar_1+br_2+cr_3\le(a+b+c-2)(r-q).
\]
By~\eqref{eq:step2}, $z\ge s_1$ and~\eqref{eq:step1},
\begin{align*}
  abc&\le(a-2)s_1+bs_2+cs_3+ar_1+br_2+cr_3\\
     &\le(a-2)(q-A)+b(q-B)+c(q-C)+ar_1+br_2+cr_3\\
     &\le(a+b+c-2)\,q-a^2-b^2-c^2+2a
        +a(a-A)+b(b-B)+c(c-C)+ar_1+br_2+cr_3 ,
\end{align*}
using $(a-2)(q-A)=(a-2)q-a^2+2a+(a-2)(a-A)$ and $(a-2)(a-A)\le a(a-A)$.
With the previous inequality this is the second alternative
of~\eqref{eq:lower}.

For $a=b=c=n$ the second alternative reads $r\ge n+n^3/(3n-2)$, and the
first, $r\ge n^2$, implies it because
$(n^2-n)(3n-2)-n^3=n(2n-1)(n-2)\ge0$.
\end{proof}

Since $n^3/(3n-2)=n^2/3+2n/9+O(1)$, the bound~\eqref{eq:floor} is $n$ above
the count of parameters~\eqref{eq:count}, and no regular decomposition of
zero gives a linear coefficient below $11/9$.

\paragraph{Unions of blocks.}
A \emph{block} is a family $x$ in $K^n\ot K^n\ot K^n$ with $\Phi(x)=0$ whose
factors lie in nonzero subspaces $U,V,W$, of dimensions $\xi,\eta,\omega$,
and whose pair spans are $\mathcal S_1(x)=V\ot W$, $\mathcal S_2(x)=U\ot W$
and $\mathcal S_3(x)=U\ot V$.

\begin{lemma}[Cost and yield of a block]\label{lem:block}
A block of length $r$ satisfies
\[
  r\ge\max\{\eta\omega+\xi,\ \xi\omega+\eta,\ \xi\eta+\omega\}
  \qquad\text{and}\qquad
  \dim\mathcal T(x)\le n(\xi\eta+\xi\omega+\eta\omega)-2\xi\eta\omega .
\]
\end{lemma}

\begin{proof}
The products $u_t\ot w_t$ span $U\ot W$ and $W\ne0$, so the $u_t$ span $U$,
and Lemma~\ref{lem:counts}\,(ii) gives $\eta\omega+\xi\le r$; the other
two bounds follow by symmetry. The tangent space lies in $P_1+P_2+P_3$ with
$P_1=K^n\ot V\ot W$, $P_2=U\ot K^n\ot W$, $P_3=U\ot V\ot K^n$, all
containing $P_0=U\ot V\ot W$. Hence
$\dim(P_1+P_2+P_3)\le\dim P_0+\sum_i\dim(P_i/P_0)
=n(\xi\eta+\xi\omega+\eta\omega)-2\xi\eta\omega$.
\end{proof}

\begin{lemma}[Efficiency]\label{lem:efficiency}
Let $n\ge8$ and $1\le\xi\le\eta\le\omega\le n$ be integers. Then
\[
  E(\xi,\eta,\omega):=\frac{n(\xi\eta+\xi\omega+\eta\omega)-2\xi\eta\omega}{\eta\omega+\xi}
  \;\le\;\max_{1\le s\le n}\frac{s(3n-2s)}{s+1}
  \;\le\;3n+4-2\sqrt{6n+4}.
\]
\end{lemma}

\begin{proof}
Note $E(s,s,s)=s(3n-2s)/(s+1)$. If $\eta\ge2$, then
\[
  E(\xi,\eta,\eta)-E(\xi,\eta,\omega)
  =\frac{(\omega-\eta)\,\xi\,\bigl(n(\eta^2-\xi-\eta)+2\xi\eta\bigr)}
        {(\eta\omega+\xi)(\eta^2+\xi)}\;\ge\;0,
\]
and if moreover $\eta\le n-1$, then
\[
  E(\eta,\eta,\eta)-E(\xi,\eta,\eta)
  =\frac{(\eta-\xi)\,\eta\,\bigl(2\eta(n-\eta)-n\bigr)}
        {(\eta^2+\xi)(\eta+1)}\;\ge\;0,
\]
which gives the first inequality with $s=\eta$. Otherwise compare with
$E(2,2,2)=2n-8/3$. If $\eta=1$, then $\xi=1$ and
$E(1,1,\omega)=2n-2-(n-2)/(\omega+1)\le2n-2-(n-2)/(n+1)\le2n-8/3$, the last
step because $n\ge8$. If $\eta=n$, then $\omega=n$ and
$E(\xi,n,n)=n^3/(n^2+\xi)<n\le2n-8/3$. For the second inequality put
$\tau=s+1$; then $s(3n-2s)/(s+1)=3n+4-2\tau-(3n+2)/\tau\le3n+4-2\sqrt{2(3n+2)}$.
\end{proof}

\begin{theorem}[Block obstruction]\label{thm:block}
Let $K$ be a field, $n\ge8$, and let $x_1,\dots,x_N$ be blocks in
$K^n\ot K^n\ot K^n$, of lengths $r_1,\dots,r_N$, whose tangent spaces
together span $K^n\ot K^n\ot K^n$. Then
\[
  \sum_{i=1}^Nr_i\;\ge\;\frac{n^3}{3n+4-2\sqrt{6n+4}}
  \;=\;\frac{n^2}{3}+\frac{2\sqrt6}{9}\,n^{3/2}+O(n).
\]
\end{theorem}

\begin{proof}
Order the three modes of each block so that $\xi_i\le\eta_i\le\omega_i$;
then $r_i\ge\eta_i\omega_i+\xi_i$, which is the largest of the three bounds
of Lemma~\ref{lem:block}. That lemma and Lemma~\ref{lem:efficiency} give
$\dim\mathcal T(x_i)\le E_nr_i$ with $E_n=3n+4-2\sqrt{6n+4}
=\tfrac12(\sqrt{6n+4}-2)^2>0$, and $n^3\le\sum_i\dim\mathcal T(x_i)$. The
expansion follows from $\sqrt{6n+4}=\sqrt{6n}+O(n^{-1/2})$.
\end{proof}

The coefficient $2\sqrt6/9$ is the one in the bound $B(n)$
of~\cite[Lemma~5.1]{BM}, so no choice of block shapes improves the
second-order term of that bound. The families of
Sections~\ref{sec:family}--\ref{sec:crossed} have length $n^2/3+O(n)$, so by
Theorem~\ref{thm:block} they are not unions of blocks once $n$ is large: in
them a cancellation term serves many ordinary terms at once.

\section{Open problems}\label{sec:open}

The assertions inside the following problems are not formalized.

\begin{problem}[The linear coefficient]\label{prob:coefficient}
Determine
\[
  \limsup_{n\to\infty}\frac{\MaxR_K(n,n,n)-n^2/3}{n}\in\Bigl[\frac29,\frac{104}{45}\Bigr].
\]
By Theorem~\ref{thm:lower} every upper bound obtained from a regular
decomposition of zero has linear coefficient at least $11/9$. Within the bilinear block
family, rank computations at random points indicate that sharing more
vectors makes the corank of a cell grow with $m$, so that $10/3$ may be the
limit of this family. In the crossed model of Section~\ref{sec:crossed},
also with groups of dimensions $r_p,s_q$ other than two, a pair $(p,q)$
appears to carry at most $\min(r_p,s_q)-1$ labels, which forces a
coefficient of at least $4/\sqrt3$; the member $d=45$ is within $0.002$ of
it. A smaller
coefficient seems to need a different local model, or a family whose sum
is close to the unit tensor.
\end{problem}

\begin{problem}[Positive characteristic]\label{prob:padding}
Are there seeds for blocks of dimension two whose determinants are powers
of two, so that part~\textup{(i)} of Theorem~\ref{thm:crossed} holds over
every algebraically closed field of characteristic different from two? In
characteristic two, is $\MaxR_K(n,n,n)=n^2/3+O(n)$?
\end{problem}

\begin{problem}[Unbalanced formats]
Does the bilinear block family generalize to formats
$\lfloor an\rfloor\times\lfloor bn\rfloor\times\lfloor cn\rfloor$, giving
$\MaxR=\frac{abc}{a+b+c}n^2+O(n)$ as in~\cite[Theorem~1.1]{BM} with a
linear error term?
\end{problem}

\paragraph{Acknowledgement.}
AI tools were used in finding the constructions, in the computations, in
the Lean formalization and in writing this paper.

\appendix

\section{Blocks of dimension two: the coefficient \texorpdfstring{$10/3$}{10/3} for every \texorpdfstring{$n$}{n}}\label{app:general}

For $n=3m+1$ and $n=3m+2$, Theorem~\ref{thm:main}
pads the format to $3m+3$, which costs about $4n/3$ terms. In this section
we avoid the padding with blocks of dimension two, at the price of seed
determinants with odd prime factors. Throughout, $K$ is an infinite field
whose characteristic is not one of the primes of
Lemma~\ref{lem:mixedseeds}; for instance $K$ of characteristic zero.

\paragraph{Blocks of two sizes.}
Let $n\ge2$ and write $n=3m+2t$ with $t\in\{0,1,2\}$ and $m\ge0$, so that
$t=0,1,2$ according as $n\equiv0,2,1\pmod3$. Split each factor into
$M=m+t$ blocks, the \emph{standard} blocks $0,\dots,m-1$ of dimension
$d_i=3$ and the \emph{small} blocks $m,\dots,M-1$ of dimension $d_i=2$. The
parameters are as in Definition~\ref{def:family}, except that
$f_{i,s},f'_{i,s},g_{i,s},g'_{i,s}\in K^{d_i}$. The position $(i,j)$
carries the labels
\[
  \Lambda(i,j)=\begin{cases}\{0,1,2\}&\text{if $i$ and $j$ are standard,}\\
  \{0,2\}&\text{otherwise,}\end{cases}
\]
and the ordinary terms are the terms~\eqref{eq:ordinary} with
$s\in\Lambda(i,j)$, still with $p_{1,j}=p_{0,j}$ and $q_{2,i}=q_{1,i}$.
The labels $0$ and $2$ lie in different sharing groups on both sides,
which is why they are kept at the positions involving a small block.

\paragraph{Cancellation.}
The proof of Proposition~\ref{prop:residual} applies verbatim. For a
block $j$ and a group $G\in\{\{0,1\},\{2\}\}$ let $\Gamma$ be the set of
labels of $G$ that occur in column $j$. The collapsed sum
$\sum_i\sum_{s\in\Gamma}a_{ijs}\ot b_{ijs}\in A\ot B_j$ is written with
$d_j$ terms in a basis of $B_j$ if $2|\Gamma|\ge d_j$, and otherwise with
the $2|\Gamma|$ terms of the bilinear expansion
$b_{ijs}=\iota_j(g_{j,s})+\mu_i\,\iota_j(g'_{j,s})$. The rows are treated
in the same way with the groups $\{0\}$ and $\{1,2\}$. A standard block
then costs $3+2=5$ terms on each side, as before, and a small block
costs $2+2=4$. The length is
\[
  3m^2+2\bigl(M^2-m^2\bigr)+2(5m+4t)=L(n),
\]
with $L(n)$ as in Theorem~\ref{thm:crossed}: for $t=1$ it is
$3m^2+14m+10=(n^2+10n+6)/3$, and for $t=2$ it is
$3m^2+18m+24=(n^2+10n+16)/3$.

\paragraph{Cells.}
Lemma~\ref{lem:cells} holds with cells
$\cell_{i_0j_0}=A_{i_0}\ot B_{j_0}\ot C$ of dimension $d_{i_0}d_{j_0}n$,
with the labels restricted to $\Lambda$, and with one more kind of column:
\textup{(v)} the second-factor variations, in the direction of a basis
vector of $B_{j_0}$, of the $q$-side cancellation terms of block $i_0$.
These lie in $\cell_{i_0j_0}$, because the first factors of those terms
lie in $A_{i_0}$, and as for \textup{(iv)} each such variation is used by
one cell only.

\paragraph{Specialization.}
The \emph{type} of a cell records whether $i_0$ and $j_0$ are standard or
small and whether $i_0=j_0$: there are six types, $33$ diagonal, $33$
off-diagonal, $32$, $23$, $22$ diagonal and $22$ off-diagonal. Let $S^+$
consist of $i_0$, $j_0$, all small blocks, and, if the number of the
remaining standard blocks is odd, one of them. The other standard blocks
are split into pairs, as in Section~\ref{sec:special}. The specialization
puts $\lambda_{j_0}=\mu_{i_0}=0$, gives $f,f',g,g'$ at $i_0$ and $j_0$ fixed
integer values that depend only on the type, and gives the blocks of
$S^+$ and of each pair fixed integer values of $\lambda,\mu$ and of the
vectors $p_{0,k},p_{2,k},q_{0,k},q_{1,k}$, supported on $C_{S^+}$
respectively $C_U$. All other parameters are zero. A fixed set of
selected columns is named as in Section~\ref{sec:special}: for the special
part, a subset of the columns \textup{(i)}--\textup{(v)} that vary terms
in rows and columns of $S^+$; for each pair, the third-factor variations
along $C_U$ and the first- and second-factor variations of the ordinary
terms at the positions $(k,j_0)$ and $(i_0,k)$ with $k\in U$. For a pair
in a cell of type $22$ these are $28$ columns, of which a fixed set of
$24$ is used. The data are in the companion file
seeds\_mixed.json.

\begin{lemma}[Seeds for blocks of two sizes]\label{lem:mixedseeds}
For each type the pair columns, restricted to the rows of
$A_{i_0}\ot B_{j_0}\ot C_U$, form a square \emph{unit seed}, and for each
type, each $t\in\{1,2\}$ and each parity of the number of remaining
standard blocks, the special columns restricted to the rows of
$A_{i_0}\ot B_{j_0}\ot C_{S^+}$ form a square \emph{special seed}. These
$28$ integer matrices, six unit seeds and $22$ special seeds of sizes $8$
to $117$, are nonsingular; the primes
dividing their determinants are $2$, $3$, $5$, $7$, $23$, $29$, $71$,
$4561$, $12451$ and $314693$.
\end{lemma}

\begin{proof}
A finite computation of integer determinants; the formalization checks the
same matrices, generated from seeds\_mixed.json.
\end{proof}

\begin{proposition}[A regular decomposition of zero for every $n$]\label{prop:general}
Let $n\ge2$ and let $K$ be as above. There is a regular decomposition of
zero of length $L(n)$ in $K^n\ot K^n\ot K^n$.
\end{proposition}

\begin{proof}
For $n\equiv0\pmod3$ this is Theorem~\ref{thm:family}. Otherwise the proof
of Proposition~\ref{prop:cell} applies to every cell. The third factors in
the special columns lie in $C_{S^+}$: the third-factor variations are
taken along $C_{S^+}$, the vectors $p_{s,j_0}$, $q_{s,i_0}$ and
$p_{s,k},q_{s,k}$ with $k\in S^+$ lie in $C_{S^+}$, and the cancellation
columns \textup{(iv)} and \textup{(v)} have third factors $p_{s,j_0}$ and
$q_{s,i_0}$. The columns of a pair $U$ have third factors in
$C_{S^+}\oplus C_U$, and their entries on the rows of $C_U$ involve only
the type data and the pair data, so they form the unit seed of the type.
The selected minor is therefore block upper triangular, with the special
seed and copies of the unit seed on the diagonal, and its determinant is,
up to sign, a product of seed determinants, nonzero in $K$.
The proof of Theorem~\ref{thm:family} then gives a point at which every
cell is surjective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:crossed}\textup{(i)}]
Let $K$ be $\RR$ or algebraically closed of characteristic zero.
Proposition~\ref{prop:general} gives a regular decomposition of zero of
length $L(n)$, and Theorem~\ref{thm:bm} gives $\MaxR_K(n,n,n)\le L(n)$;
Proposition~\ref{prop:transfer} transfers this to real closed fields.
Since $16\ge6\ge0$, $L(n)\le(n^2+10n+16)/3$.
\end{proof}

\section{Crossed subspaces: the coefficients \texorpdfstring{$7/3$}{7/3} and \texorpdfstring{$104/45$}{104/45}}\label{app:crossed}

Part~\textup{(ii)} is treated first, and part~\textup{(iii)} is
treated at the end. The construction
keeps the architecture of Sections~\ref{sec:family}--\ref{sec:proof}:
ordinary terms whose sum collapses along the third factor, cancellation
terms that take part in the regularity argument, cells, and block
triangular minors. It changes the local model. The blocks have dimension
$12$, and the first and second factors of an ordinary term lie in
two-dimensional subspaces chosen from two families of seven, crossed
against each other by the labels.

\paragraph{Labels.}
Let $\mathcal G=\ZZ/7$. Order the pairs $(p,q)\in\mathcal G^2$ as
$(p,p+k)$ for $k=0,\dots,6$ and, inside each $k$, $p=0,\dots,6$; the
\emph{labels} are the first $48$ of these $49$ pairs, so that only
$(6,5)$ is omitted. For a label $s$ write $p(s)$ and $q(s)$ for its two
coordinates, and extend the labels periodically to all $s\ge0$. Every
$p\in\mathcal G$ occurs as $p(s)$ for at most seven labels, and every pair
occurs at most once among the first $48$.

\paragraph{The family for $n=12m$.}
Split $A=B=C=K^{12m}$ into blocks $A_i$, $B_j$, $C_k\cong K^{12}$. The
parameters are, for every block $i$ and $q\in\mathcal G$, vectors
$e_{i,q,1},e_{i,q,2}\in A_i$; for every block $j$ and $p\in\mathcal G$,
vectors $f_{j,p,1},f_{j,p,2}\in B_j$; vectors $y_{j,p},z_{i,q}\in C$; and
scalars $\alpha_{ijs\ell},\beta_{ijs\ell}$ for $\ell\in\{1,2\}$. Put
$A_{i,q}=\langle e_{i,q,1},e_{i,q,2}\rangle$ and
$B_{j,p}=\langle f_{j,p,1},f_{j,p,2}\rangle$. The $48m^2$ ordinary terms
are
\[
  a_{ijs}=\sum_\ell\alpha_{ijs\ell}\,e_{i,q(s),\ell}\in A_{i,q(s)},\qquad
  b_{ijs}=\sum_\ell\beta_{ijs\ell}\,f_{j,p(s),\ell}\in B_{j,p(s)},\qquad
  c_{ijs}=y_{j,p(s)}+z_{i,q(s)},
\]
for all blocks $i,j$ and labels $0\le s<48$. The $28m$ cancellation terms
are
\[
  \Bigl(-\!\!\sum_{i,\ s:\,p(s)=p}\!\!\beta_{ijs\ell}\,a_{ijs},\
  f_{j,p,\ell},\ y_{j,p}\Bigr),\qquad
  \Bigl(e_{i,q,\ell},\ -\!\!\sum_{j,\ s:\,q(s)=q}\!\!\alpha_{ijs\ell}\,b_{ijs},\
  z_{i,q}\Bigr),
\]
one for each $(j,p,\ell)$ and each $(i,q,\ell)$. Splitting $c_{ijs}$ and
expanding $b_{ijs}$, respectively $a_{ijs}$, in the chosen bases shows, as
in Proposition~\ref{prop:residual}, that the $48m^2+28m$ terms sum to zero
over every commutative ring. Note that $n^2/3=48m^2$ and $7n/3=28m$.

\paragraph{Cells.}
Lemma~\ref{lem:cells} holds verbatim for this family with $27m$ replaced by
$144\cdot12m$. The columns of $J_{i_0j_0}$ are the third-factor variations
of the terms at position $(i_0,j_0)$; the variations in the direction of
$A_{i_0}$ of the first factors of all terms whose second factor lies in
$B_{j_0}$, namely the ordinary terms $(k,j_0,s)$ and the $y$-side
cancellation terms of $j_0$; and the variations in the direction of
$B_{j_0}$ of the second factors of all terms whose first factor lies in
$A_{i_0}$, namely the ordinary terms $(i_0,k,s)$ and the $z$-side
cancellation terms of $i_0$. Each parameter coordinate is used in one cell
only, so surjectivity of every $J_{i_0j_0}$ implies surjectivity of the
whole differential.

\paragraph{Local matrices.}
Fix a cell $(i_0,j_0)$ and let $S=\{i_0,j_0\}$. Specialize $y_{j_0,p}$,
$z_{i_0,q}$, and if $i_0\ne j_0$ also $y_{i_0,p}$ and $z_{j_0,q}$, into
$C_S=\bigoplus_{k\in S}C_k$, and specialize $y_{k,p},z_{k,q}$ into $C_k$
for $k\notin S$. Order the rows of $J_{i_0j_0}$ by the blocks $C_k$, with
$C_S$ first. For $k\notin S$ the columns whose entries on the rows
$A_{i_0}\ot B_{j_0}\ot C_k$ can be nonzero are
\begin{equation}\label{eq:slice}
  a_{i_0j_0s}\ot b_{i_0j_0s}\ot\iota_k(e_c),\qquad
  \iota_{i_0}(e_a)\ot b_{kj_0s}\ot z_{k,q(s)},\qquad
  a_{i_0ks}\ot\iota_{j_0}(e_b)\ot y_{k,p(s)},
\end{equation}
$576$ columns each, and their other entries lie on the rows of $C_S$.
Call the $1728\times1728$ matrix of their entries on
$A_{i_0}\ot B_{j_0}\ot C_k$ the \emph{interior matrix} $G$. It depends on
the bases of $A_{i_0,q}$ and $B_{j_0,p}$, the coefficients of the target
terms, the coefficients of $b_{kj_0s}$ and $a_{i_0ks}$, and the fourteen
vectors $y_{k,p},z_{k,q}$. On the rows of $C_S$ the remaining columns form
the \emph{core}: for $i_0=j_0$ the matrix $H_{\mathrm d}$ of size
$1728\times2064$ with the third-, first- and second-factor variations of the
target terms and the cancellation columns, and for $i_0\ne j_0$ the matrix
$H_{\mathrm o}$ of size $3456\times3792$, which in addition contains the
first-factor variations of the terms $(j_0,j_0,s)$ and the second-factor
variations of the terms $(i_0,i_0,s)$. As in
Proposition~\ref{prop:cell}, a selection of $|C_S|\cdot144$ core columns
followed by all columns~\eqref{eq:slice} for every $k\notin S$ gives a
block upper triangular square minor of $J_{i_0j_0}$, with a square minor of
the core and one copy of $G$ for each $k\notin S$ on the diagonal.

\begin{lemma}[Certificates for $d=12$]\label{lem:cert12}
There are integer values of the parameters at which $\det G\ne0$, a
$1728\times1728$ minor of $H_{\mathrm d}$ is nonzero, and a
$3456\times3456$ minor of $H_{\mathrm o}$ is nonzero. The last minor is,
after grouping the rows by the two summands of $C_S$, block triangular with
diagonal blocks a minor of $H_{\mathrm d}$ and a copy of $G$, so it is the
product of two determinants of order $1728$.
\end{lemma}

The two determinants of order $1728$ are integers with about $11\,000$
decimal digits; they were evaluated exactly over the integers. Together with the
boundary seeds below, these are the computations behind
part~\textup{(ii)}; Theorem~\ref{thm:main} uses none of them.

\begin{proposition}\label{prop:crossed}
Let $K$ be a field of characteristic zero and $m\ge1$. There is a regular
decomposition of zero of length $48m^2+28m$ in $K^{12m}\ot K^{12m}\ot
K^{12m}$, with integer coordinates.
\end{proposition}

\begin{proof}
For each cell, the selected minor is a polynomial in the parameters with
integer coefficients. On the linear subspace defined by the specialization
above it factors as a product of a core minor and one interior determinant
for each $k\notin S$. By Lemma~\ref{lem:cert12} each factor is a nonzero
polynomial on that subspace, so their product is nonzero, and so is the
minor. The product over all $m^2$ cells is a nonzero integer polynomial,
which does not vanish at some integer point; there every cell is
surjective, and the sum is zero by construction.
\end{proof}

As in Section~\ref{sec:proof}, the certificates of different factors need
not agree on the parameters they share.

\paragraph{Formats not divisible by twelve.}
Write $n=12m+H$ and add boundary blocks of dimensions $h_1,\dots,h_r$ with
$\sum h_t=H$ and $h_t\in\{3,5,7\}$, chosen by the residue of $n$ modulo
$12$: for $n\equiv0,1,\dots,11$ the dimensions are none, $(3,5,5)$, $(3,3,3,5)$, $(3)$,
$(3,3,5,5)$, $(5)$, $(3,3)$, $(7)$, $(3,5)$, $(3,3,3)$, $(5,5)$ and $(3,3,5)$. A boundary block $\beta$ of dimension
$h$ carries one group per label, $4h$ groups in all, each equal to the
whole block, and its own vectors $y_{\beta,s},z_{\beta,s}\in C$ for every
label. Each position pairing a boundary block with a $12$-block carries $4h$
ordinary terms with labels $0,\dots,4h-1$, whose $12$-block factor lies in
the subspace of that label and whose boundary factor is free; positions
pairing two boundary blocks carry none. Expanding the boundary factors in
the standard basis costs $h$ cancellation terms per group, $8h^2$ per
boundary block. Finally, with $e_1,\dots,e_H$ the standard basis of the
boundary part of $A$ and $B$, add the $H(H+12)$ auxiliary terms
$(e_x,e_x,W_\ell)$, $1\le x\le H$, $1\le\ell\le H+12$, with free
$W_\ell\in C$, and the $H^2$ terms $(-e_x,e_{x'},T_{xx'})$ with
$T_{xx}=\sum_\ell W_\ell$ and $T_{xx'}=0$ for $x\ne x'$. The sum is zero,
and the length is
\begin{equation}\label{eq:crossedlength}
  48m^2+8Hm+28m+8Q+2H^2+12H
  =\frac{n^2}{3}+\frac73n+8Q+\frac{5H^2+29H}{3},\qquad Q=\sum_th_t^2 .
\end{equation}

For a cell between two $12$-blocks, each boundary block $\beta$ is one more
slice, with the matrix $G(12,12,h)$ of the columns~\eqref{eq:slice} on
$A_{i_0}\ot B_{j_0}\ot C_\beta$. For a cell $(\beta,j_0)$ the special third
space is the sum of all boundary blocks of $C$ and $C_{j_0}$, of dimension
$H+12$; with the $W_\ell$ specialized to a basis of it, the second-factor
variations of the auxiliary terms fill the whole core, and every other
$12$-block $k$ contributes a slice $G(h,12,12)$. The cells $(i_0,\beta)$ are
symmetric, with slices $G(12,h,12)$, and the cells between two boundary
blocks are filled by the third-factor variations of the terms
$(-e_x,e_{x'},T_{xx'})$, including those with $T_{xx'}=0$.

\begin{lemma}[Boundary certificates]\label{lem:certb}
For $h\in\{3,5,7\}$ there are integer values of the parameters at which the
three square matrices $G(12,12,h)$, $G(h,12,12)$, $G(12,h,12)$, of order
$144h$, are nonsingular. The parameters are shared as in the global family:
the large-block factors lie in the subspaces of their labels and the
large-block vectors $y_{k,p},z_{k,q}$ are shared by the labels with the same
group.
\end{lemma}

The nine determinants were evaluated exactly in the same way.

\begin{proposition}\label{prop:crossedall}
Let $K$ be a field of characteristic zero, let $n=12m+H$ with $m\ge1$, and
take the boundary blocks above. There is a regular
decomposition of zero in $K^n\ot K^n\ot K^n$ of
length~\eqref{eq:crossedlength}, which is at most $n^2/3+7n/3+3376/3$.
\end{proposition}

\begin{proof}
The sum is zero by construction. The proof of
Proposition~\ref{prop:crossed} applies to every cell, with
Lemma~\ref{lem:certb} for the boundary slices, the auxiliary terms for the
cores of the cells meeting a boundary block, and the terms
$(-e_x,e_{x'},T_{xx'})$ for the cells between boundary blocks. It gives a
point at which every cell is surjective. The bound on the length is the
largest value of $8Q+(5H^2+29H)/3$ over the twelve residues, which is
$3376/3$, at $n\equiv4$, $H=16$, $Q=68$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:crossed}\textup{(ii)} \textup{(computation)}]
Let $K$ be $\RR$ or algebraically
closed of characteristic zero. For $n=12m$,
Proposition~\ref{prop:crossed} and Theorem~\ref{thm:bm} give
$\MaxR_K(n,n,n)\le48m^2+28m$. If $n=12m+H$ with $m\ge1$ and $H$ as
above, Proposition~\ref{prop:crossedall} gives the
bound $n^2/3+7n/3+3376/3$. Otherwise $n<28$; then $n=1$, where
$\MaxR_K=1$, or part~\textup{(i)} applies, and
$(n^2+10n+16)/3\le(n^2+7n+3376)/3$ since $n\le1\,120$.
Proposition~\ref{prop:transfer} transfers both bounds to real closed
fields.
\end{proof}

\paragraph{Blocks of dimension $45$.}
Part~\textup{(iii)} of Theorem~\ref{thm:crossed} uses the same family with
other combinatorial data. The blocks have dimension $45$, there are $26$
groups on each side, $p,q\in\{0,\dots,25\}$, each with a two-dimensional
subspace $A_{i,q}\subseteq A_i$ and $B_{j,p}\subseteq B_j$, and the labels
are the $675$ pairs
\[
  E=\{0,\dots,25\}^2\setminus\{(25,24)\},\qquad s=(p,q)\in E .
\]
The ordinary terms and the cancellation terms are those of the family for
$n=12m$, with $E$ in place of the $48$ labels and $26$ groups in place of
seven. For $n=45m$ there are $675m^2$ ordinary terms and $2\cdot26\cdot2m=104m$
cancellation terms, and $n^2/3=675m^2$, $104n/45=104m$.

The cells and the cell decomposition are unchanged. The specialization
differs slightly from the one for $d=12$. For a cell $(i_0,j_0)$ put
$y_{j_0,p}$ and $z_{i_0,q}$ into $C_{i_0}$; if $i_0\ne j_0$ put $y_{i_0,p}$
and $z_{j_0,q}$ into $C_{j_0}$; and put $y_{k,p},z_{k,q}$ into $C_k$ for
the other blocks. Then the third-factor, first-factor and second-factor
variations of the target terms and the cancellation columns of $j_0$ and
$i_0$ are supported on $A_{i_0}\ot B_{j_0}\ot C_{i_0}$; call the
$91\,125\times95\,805$ matrix they form the \emph{core}~$D$. For every
$k\ne i_0$, including $k=j_0$, the columns~\eqref{eq:slice} form, on
$A_{i_0}\ot B_{j_0}\ot C_k$, an interior matrix $G$ of order $91\,125$, and
their other entries lie on the rows of $C_{i_0}$. So a square minor of $D$
followed by all interior columns is block upper triangular, and the core is
a single block in every cell.

Write $n=45m+H$ with boundary blocks of dimensions $3$ and $5$. A boundary
block of dimension $h$ uses a fixed list $S_h\subseteq E$ of $15h$ labels
for its positions against each $45$-block; its free factor is
unrestricted, and its third vectors are chosen per label, not per group.
Expanding the free factors costs $30h^2$ cancellation terms per boundary
block, and the auxiliary and residual terms are as before, now
$H(H+45)$ and $H^2$ of them. The length is
\begin{equation}\label{eq:length45}
  675m^2+30Hm+104m+30Q+2H^2+45H
  =\frac{n^2}{3}+\frac{104}{45}n+30Q+\frac53H^2+\frac{1921}{45}H,
\end{equation}
with $Q$ the sum of the squares of the boundary dimensions. For each
residue $r$ of $n$ modulo $45$ take $H=r$, or $H=r+45$ when
$r\in\{1,2,4,7\}$, written as $3a+5b$ with $9a+25b$ least; the largest
value of the last three terms of~\eqref{eq:length45} is $540\,292/45$, at
$H=52$, $a=14$, $b=2$. As before, every boundary slice of a cell between
two $45$-blocks is a matrix $G(45,45,h)$, of order $2025h$; the cells
$(\beta,j_0)$ and $(i_0,\beta)$ have the auxiliary core and slices
$G(h,45,45)$ and $G(45,h,45)$; and the cells between boundary blocks are
filled by the residual terms.

\begin{lemma}[Certificates for $d=45$]\label{lem:cert45}
There are integer parameters at which $G$ and $D$ have rank $91\,125$, and,
for $h\in\{3,5\}$ and the lists $S_h$, integer parameters at which the six
matrices $G(45,45,h)$, $G(h,45,45)$, $G(45,h,45)$, of order $2025h$, are
nonsingular.
\end{lemma}

These ranks were computed modulo $1009$ and modulo $65\,521$ by two
independent programs, after eliminating the $675\cdot45$ third-factor
variations of the target terms; full rank modulo a prime implies full
rank over~$\QQ$. As in Proposition~\ref{prop:crossed}, the parameters for
different factors need not agree.

\begin{proposition}\label{prop:crossed45}
Let $K$ be a field of characteristic zero and $n=45m+H$ with $m\ge0$ and $H$
as above. There is a regular decomposition of zero in $K^n\ot K^n\ot K^n$
of length~\eqref{eq:length45}, which is at most
$n^2/3+104n/45+540\,292/45$; for $n=45m$ the length is $675m^2+104m$.
\end{proposition}

\begin{proof}
The sum is zero by construction. Every cell minor is block upper triangular
with diagonal blocks from Lemma~\ref{lem:cert45}, a permutation matrix from
the auxiliary terms, or a signed identity from the residual terms, so it is
a nonzero polynomial with integer coefficients. The product over all cells
does not vanish at some integer point, where every cell is surjective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:crossed}\textup{(iii)} \textup{(computation)}]
Let $K$ be $\RR$ or algebraically closed of characteristic zero. If $n\ge H$
for the $H$ chosen by the residue of $n$, Proposition~\ref{prop:crossed45}
and Theorem~\ref{thm:bm} give the bound. Otherwise $n<52$ and
$\MaxR_K(n,n,n)\le n^2\le n^2/3+104n/45+540\,292/45$.
Proposition~\ref{prop:transfer} transfers the bounds to real closed fields.
\end{proof}

\paragraph{Checks.}
The parameters of the certificate lemmas were found by computer search. For
$d=45$ we rebuilt all eight matrices with a separate program and found full
rank modulo $65\,521$ as well as $1009$. Independently of the certificates,
a direct implementation of the $d=12$ construction at random integer
parameters gives an exact zero sum and a surjective differential for
thirteen values of $n$ between $12$ and $36$, including boundary blocks of
each size; for $d=45$ the zero sum was checked at $n=90,93,95,98$. The
parameters of all these certificates, the scripts that check them, and the
seeds of Section~\ref{sec:special} and Appendix~\ref{app:general} are in
the folder maxrank-linear-error/paper of the repository cited in the
introduction, and in the ancillary files of this paper.

\end{document}